\documentclass[11pt,a4paper,twoside]{article}
\usepackage[width=153mm,top=28mm,bottom=28mm,headheight=15pt,headsep=7.5mm,footskip=12mm,centering]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,needspace,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Positive modular measures at the Virasoro threshold},pdfauthor={Bodi Shaibat},
 pdfsubject={Mathematical physics. Proposed proof. Revision 1.0},
 pdfkeywords={modular invariance, positive measures, conformal field theory, automorphic forms}}
\allowdisplaybreaks[1]
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pub}[2]{\href{https://doi.org/#1}{#2}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.7ex minus -.2ex}{1.35ex plus .25ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0pt}{1.75em}{#1}{#2}}
\renewcommand{\tableofcontents}{\par\medskip\centerline{\normalsize\bfseries Contents}\smallskip\begingroup\small\@starttoc{toc}\endgroup}
\def\@begintheorem#1#2{\trivlist\item[\hskip\labelsep\bfseries #1\ #2.]\normalfont\ignorespaces}
\def\@opargbegintheorem#1#2#3{\trivlist\item[\hskip\labelsep\bfseries #1\ #2\ \normalfont(#3).]\normalfont\ignorespaces}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\head}[1]{\par\addvspace{.6\baselineskip}\Needspace{3\baselineskip}\noindent\textit{#1}\enspace\ignorespaces}
\newcommand{\qedsymbol}{\ensuremath{\square}}
\newcommand{\qed}{\unskip\nobreak\hfill\penalty50\hskip.4em\hbox{\qedsymbol}}
\newenvironment{proof}[1][Proof]{\par\addvspace{.48\baselineskip}\Needspace{2.9\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}{\ifhmode\qed\else\nobreak\noindent\hfill\qedsymbol\fi\par\addvspace{.55\baselineskip}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{1.6em}\setlength{\rightmargin}{1.6em}\setlength{\parsep}{0pt}}\item\relax\small\textbf{Abstract.}\enspace\ignorespaces}{\end{list}}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Positive modular measures at the Virasoro threshold}{opening}
\begin{center}
{\LARGE\bfseries Positive modular measures\\[3pt]at the Virasoro threshold\par}
\vspace{12pt}
{\large Bodi Shaibat\par}
\vspace{5pt}
{\small\itshape Preprint, revision 1.0\quad $\cdot$\quad 17 December 2026\par}
\end{center}

\begin{abstract}
We study separately modular invariant additions to a Virasoro spectrum with
nonnegative total shifted energy. We propose that every positive addition with
finite partition sum at all positive temperatures has a unique decomposition into a
diagonal continuum and a positive mixture of circle spectra. The scalar atom at
threshold fixes the mass of the mixture. The spin-one measure determines all nonzero
spins. In particular, a spectrum without a threshold atom is diagonal. The proof
tests the Eisenstein contribution at products of distinct primes and the Maass cusp
forms at prime spins. A subtraction at the cusp accommodates arbitrarily slow decay
of the remaining scalar Laplace transform.
\end{abstract}
\tableofcontents

\Needspace{7\baselineskip}\section{The spectral question}\label{sec:question}

Suppose a modular invariant spectrum has been specified below an energy threshold.
How much can one add above it while preserving modular invariance and positivity? We
consider an addition that itself has positive spectral measures and is separately
invariant. Two spectra with the same data below threshold can also differ by a
signed redistribution, which the argument leaves open.

Write $\tau=x+iy$ with $y>0$. For integer spin $n$ let $\mu_n$ be a nonnegative
Borel measure on $[0,\infty)$. Define
\begin{equation}\label{eq:partition}
 F(\tau)=\sqrt y\sum_{n\in\mathbb Z}e^{2\pi i nx}
       \int_{[0,\infty)} e^{-2\pi y E}\,d\mu_n(E).
\end{equation}
Assume that $F(iy)<\infty$ at every $y>0$ and $F(-1/\tau)=F(\tau)$. Comparison at a
smaller height gives absolute convergence locally uniformly. Thus $F$ is continuous,
and integrality of the spins gives the other generator of modular invariance. We
allow arbitrary multiplicities, including nonintegral weights and singular
continuous measures. In particular we do not impose $E\ge |n|$ or symmetry under $n\mapsto-n$.

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize
\emph{2020 Mathematics Subject Classification.} Primary 11F72. Secondary 11F37, 81T40.\par
\smallskip
\emph{Preparation and status.} Bodi Shaibat directed the research. OpenAI Codex
developed the arguments and drafted the manuscript. ChatGPT assisted with review,
editing and typesetting. The proof awaits independent specialist review.
\end{minipage}
\clearpage

\noindent For $R>0$ define the circle sum
\begin{equation}\label{eq:circle}
 \Theta_R(\tau)=\sqrt y\sum_{a,b\in\mathbb Z}
 \exp\!\left[-\pi y\left(\frac{a^2}{R^2}+b^2R^2\right)+2\pi i xab\right].
\end{equation}
Interchanging $a$ and $b$ gives $\Theta_R=\Theta_{1/R}$, so we restrict the radius to $R\ge1$.

\Needspace{5\baselineskip}
\begin{theorem}[Positive modular measures]\label{thm:classification}
Under the hypotheses of \eqref{eq:partition} there is a unique representation
\begin{equation}\label{eq:mixture}
 F(\tau)=C+\int_{[1,\infty)}\Theta_R(\tau)\,d\nu(R),
 \qquad C\ge0,\quad \nu\ge0,\quad \int_{[1,\infty)} R\,d\nu(R)<\infty .
\end{equation}
Every such representation gives a spectrum of the stated kind. The mass of the radius measure is
\begin{equation}\label{eq:atom}
 \nu([1,\infty))=\mu_0(\{0\})=:M .
\end{equation}
For all $n$ one has $\mu_n=\mu_{-n}$ and $\operatorname{supp}\mu_n\subseteq[|n|,\infty)$.
\end{theorem}

The mass at a single point on the scalar line thus determines whether spin can occur
at all. The distribution of the mass among radii determines which energies occur at
each spin. A useful way to see the distinction is to invert the first nonzero spin.

\Needspace{5\baselineskip}
\begin{corollary}[Reconstruction from spin one]\label{cor:rows}
For $e\ge1$ put $z(e)=e+\sqrt{e^2-1}$. Then $\nu$ is the image of $\mu_1/2$ under
$e\mapsto\sqrt{z(e)}$. For each $n\ge1$,
\begin{equation}\label{eq:rows}
 \mu_{\pm n}=\sum_{d\mid n}(g_{n,d})_*\mu_1,\qquad
 g_{n,d}(e)=\frac12\left(\frac{d^2}{z(e)}
                   +\frac{n^2z(e)}{d^2}\right),
\end{equation}
where $*$ in the subscript denotes pushforward and divisors are positive. In
particular $\mu_{\pm n}([0,\infty))=2M\,d(n)$, with $d(n)$ the divisor count.
\end{corollary}

\begin{proof}
On the circle, $ab=1$ has two solutions, both of energy $(R^2+R^{-2})/2$. This map
inverts to $R^2=z(e)$ on the chosen half-line, including the endpoint. For $ab=\pm
n$ use $d=|a|$. There are again two sign choices per divisor, already counted by
$\mu_1$. The constant in \eqref{eq:mixture} contributes only to spin zero.
Identification of the measures from their Laplace transforms is justified in
Section~\ref{sec:reconstruct}.
\end{proof}

\subsection{Virasoro normalization and prior work}

Let $c>1$, $A=(c-1)/24$, $q=e^{2\pi i\tau}$ and use nondegenerate Virasoro
characters $\chi_h=q^{h-A}/\eta(\tau)$, with $\eta$ the Dedekind eta function. For a
modular invariant addition $Z$ made up of these character pairs, set
\[
  F=\sqrt y\,|\eta(\tau)|^2 Z,\qquad
  E=h+\bar h-2A,\qquad n=h-\bar h .
\]
The prefactor is modular invariant. A bound on the \emph{sum} of the two weights,
$h+\bar h\ge 2A$, suffices in Theorem~\ref{thm:classification}. Its support
conclusion then gives $h,\bar h\ge A$ separately.

When there is no atom at $(A,A)$, \eqref{eq:atom} forces $F=C$. In the character
normalization the entire addition is the diagonal continuum
\begin{equation}\label{eq:diagonal}
 h=\bar h=A+r^2,\qquad 4C\,dr\quad(r\ge0).
\end{equation}
Indeed $4\sqrt y\int_0^\infty e^{-4\pi y r^2}\,dr=1$. No nonzero addition in this
class can have a strictly positive gap in $E$.

Kaidi and Perlmutter \cite[Sec.~7.1]{KP} discuss the possibility of continuous
positive cuspidal additions in three-dimensional gravity. The order-one shift in the
threshold matters here. Taking the two lower limits $c/24$ in their equation (7.1)
literally imposes $E\ge1/12$ and hence gives zero for a separately invariant
addition of the above kind. At $A$ the answer changes. Even the constant solution
for $F$ gives a decaying function $|\eta|^2 Z=C/\sqrt y$. The result concerns this
precise character problem. A full partition function with a polar vacuum lies
outside \eqref{eq:partition}, and agreement of the polar parts does not order the
remaining spectra.

Collier, Kravchuk, Lin and Yin \cite[Sec.~3.2]{CKLY} derive the Liouville spectrum
under a bounded-spin hypothesis. Here a vanishing threshold atom plays the decisive
role, with no upper bound on spin. Benjamin et al.\ \cite[Secs.~2--3 and
App.~A]{Harm} develop the relevant harmonic analysis and treat the circle example.
Our question is the converse, namely whether the circle family and
\eqref{eq:diagonal} exhaust the positive measures in \eqref{eq:partition}.

Two related classification problems use different input. At $c=1$, Eberhardt and
Levine \cite[Thms.~1.1 and 3.1]{EL} treat discrete unitary theories. Their lattice
reduction uses atomicity, integrality and an upper density condition on the Fourier
side. Positivity in irreducible Virasoro characters can also involve subtractions in
the oscillator basis used here. Yu \cite[Prop.~5.4 and Cor.~5.5]{Yu} obtains a
bounded pairing from a positive measure with both weighted vacuum marginals. We
impose neither those marginals nor boundedness on a continuous label Hilbert space.
For example, a circle has atoms in the interior of the label space. Such an atom
survives a marginal weighted by a strictly positive vacuum density, whereas the
prescribed marginal is absolutely continuous. Finally, the shifted circle measures
in our $c>1$ application specify genus-one character data alone. Existence of a
local theory realizing such data is a separate question.

\Needspace{7\baselineskip}\section{Sparse positivity hypotheses}\label{sec:sparse}

For a continuous invariant $G$ on the upper half-plane let
\[
 G_m(y)=\int_0^1G(x+iy)e^{-2\pi i mx}\,dx .
\]
We isolate the analytic assertion behind the proof. Its nonzero-mode hypothesis uses
only a sparse set of positive integers. This separation identifies the two places
where scalar information is essential, at the cusp and at large radius.

\Needspace{5\baselineskip}
\begin{proposition}[Sparse positivity]\label{prop:sparse}
Let $F$ be continuous and invariant under $\Gamma=\mathrm{PSL}_2(\mathbb Z)$. Assume
the following conditions.
\begin{enumerate}
\item In the cusp $|F(x+iy)|=O(\sqrt y)$ uniformly in $x$. The function $s\mapsto
e^{-s/2}F_0(e^s)$ has bounded variation for $s\ge\log 2$ and limit $M\ge0$.
\item For all sufficiently large $y$, the scalar coefficient is real and $F_0(y)\ge M\sqrt y$.
\item At every height, $F_p(y)$ and $F_{pq}(y)$ are real and nonnegative for all
sufficiently large distinct primes $p,q$, with one lower bound on the primes valid
at all heights.
\end{enumerate}
Then $F$ has the representation \eqref{eq:mixture} with radius mass $M$.
\end{proposition}

For \eqref{eq:partition}, the first bound follows from $|F(x+iy)|\le F(iy)$ and the
monotonicity of $F(iy)/\sqrt y$. The scalar function in the first condition is a
decreasing Laplace transform evaluated at $2\pi e^s$, with limit $\mu_0(\{0\})$. The
other two conditions are immediate. Thus the proposition supplies the existence part
of Theorem~\ref{thm:classification}.

In the square-integrable case the sign hypothesis alone suffices. Let
$X=\Gamma\backslash\mathbb H$ with measure $d\omega=dx\,dy/y^2$.

\Needspace{5\baselineskip}
\begin{corollary}[A sign criterion in $L^2$]\label{cor:sign}
A continuous modular invariant in $L^2(X,d\omega)$ satisfying the third condition of
Proposition~\ref{prop:sparse} is constant.
\end{corollary}

The argument uses Hecke operators to read spin $n$ through the first harmonic at a
rescaled height. On the Eisenstein spectrum the Hecke multipliers are divisor sums.
Products $pq$ sample a function at $\pm\log(p/q)$ and $\pm\log(pq)$. The last two
arguments escape to infinity. Varying the ratio of the primes tests the sign of the
function everywhere. A separate calculation at primes removes the discrete cuspidal
component. It requires control of large Hecke eigenvalues even when they occur on
sets of small prime density.

\Needspace{7\baselineskip}\section{Hecke tests and the circle kernel}\label{sec:hecke}

Use the inner product $(G,H)=\int_X G\overline H\,d\omega$, linear in the first
entry. Write $\Gamma_\infty$ for the translation subgroup. Fix a real nonnegative
$w\in C_c^\infty(0,\infty)$ and a sign $\sigma=\pm1$. For $n\ge1$ define
\begin{align}
 A_{\sigma,n}(G;w)
   &=\sqrt n\int_0^\infty G_{\sigma n}(y/n) w(y)\,\frac{dy}{y^2},
      \label{eq:probe}\\
 \Psi_{\sigma,w}(\tau)
   &=\sum_{\gamma\in\Gamma_\infty\backslash\Gamma}
        w(\operatorname{Im}\gamma\tau)
        e^{2\pi i\sigma\operatorname{Re}\gamma\tau} . \label{eq:seed}
\end{align}
The seed in \eqref{eq:seed} has compact support modulo translations, so the
periodization is smooth and compactly supported on $X$. Its integral vanishes by
unfolding. With the normalization
\[
 T_nG(\tau)=\frac{1}{\sqrt n}\sum_{\substack{ad=n\\a,d>0}}
                 \sum_{b=0}^{d-1}G\left(\frac{a\tau+b}{d}\right)
\]
we have
\begin{equation}\label{eq:unfold}
 A_{\sigma,n}(G;w)=(T_nG,\Psi_{\sigma,w}).
\end{equation}
In fact the sum over $b$ retains the input frequencies $dk$ and sends them to $ak$.
The output frequency $\sigma$ forces $a=1$, $d=n$, $k=\sigma$. The multiplier is
then $n/\sqrt n$, and unfolding proves the formula. This coefficient calculation is
valid by integration over a period, without pointwise Fourier inversion.

For fixed $n$ the finitely many branch images of the compact seed strip project to a
compact part of $X$. Consequently the right side of \eqref{eq:unfold} stabilizes
under any sufficiently high truncation of $G$ in the standard fundamental domain.
All spectral limits involving this identity will first be taken at fixed $n$.

For a circle, use $d=|b|$ in \eqref{eq:circle}. The two simultaneous sign choices give
\begin{align}
 A_{\sigma,n}(\Theta_R;w)
   &=\sum_{d\mid n}k_w\big(\log(n/d^2)-2\log R\big),\label{eq:circleprobe}\\
 k_w(u)&=2\int_0^\infty w(y)y^{-3/2}e^{-2\pi y\cosh u}\,dy .
       \label{eq:kernel}
\end{align}
The kernel is even and rapidly decreasing. Replacing $d$ by $n/d$ shows that the
divisor sum is unchanged by reversing the sign of $2\log R$.

\subsection{Spectral conventions}

We use the Roelcke--Selberg resolution of the positive Laplacian
$\Delta=-y^2(\partial_x^2+\partial_y^2)$ on $X$ and its simultaneous diagonalization
with the self-adjoint operators $T_n$ \cite{Iwa,Harm}. Besides the constant, the
discrete terms are an orthonormal basis of Hecke--Maass cusp forms $\phi_j$ with
eigenvalues $1/4+t_j^2$. Choose the basis to diagonalize reflection $x\mapsto-x$ as
well. Both parities enter. Denote the real Hecke eigenvalues by $\lambda_j(n)$.

For the continuous part use $E_t(\tau)=E(\tau,1/2+it)$ with constant term
$y^{1/2+it}+\varphi(t)y^{1/2-it}$, $|\varphi(t)|=1$, and measure $dt/(4\pi)$ on
$\mathbb R$. We work on the image of the Plancherel transform, where $t$ and $-t$
obey the scattering relation. The Hecke multipliers are
\begin{equation}\label{eq:eismult}
 \lambda_t^{\rm Eis}(n)=\sum_{d\mid n}e^{it\log(n/d^2)} .
\end{equation}
Write $\Lambda(s)=\pi^{-s}\Gamma(s)\zeta(2s)$ and
$\widehat k(t)=\int_{\mathbb R} k(u)e^{-itu}\,du$. The first Fourier coefficient of
$E_t$ yields, for $s=1/2+it$,
\begin{equation}\label{eq:eis}
 B_w(t):=(E_t,\Psi_{\sigma,w})
 =\frac{2}{\Lambda(s)}\int_0^\infty w(y)y^{-3/2}K_{it}(2\pi y)\,dy
 =\frac{\widehat k_w(t)}{2\Lambda(s)} .
\end{equation}
Here $\int_{\mathbb R}e^{-z\cosh u-itu}\,du=2K_{it}(z)$ for $z>0$. In particular
$B_w$ is independent of the sign. Since the residue of $\Lambda$ at $1/2$ is $1/2$,
we have $B_w(t)=O_w(|t|)$ near zero, with a simple zero for nonzero nonnegative $w$.
This zero permits a scalar tail outside $L^2$.

\Needspace{7\baselineskip}\section{The scalar tail at the cusp}\label{sec:cusp}

A bound of order $\sqrt y$ at the cusp is borderline for the $L^2$ norm. Subtracting
the leading scalar atom need not suffice for a direct spectral expansion. For
instance, the finite measure obtained from $\alpha u^{-1-\alpha}du$ on $[1,\infty)$
by $E=e^{-u}$ has no atom at zero. For $s\ge1$ its Laplace transform at $2\pi e^s$
is at least $e^{-2\pi}s^{-\alpha}$ by restricting to $u\ge s$. For $0<\alpha\le1/2$
this fails to be square integrable in $s$. The example concerns the allowed scalar
decay in isolation. We do not assume this measure admits a modular completion.

\Needspace{5\baselineskip}
\begin{lemma}[Expansion of the spin tests]\label{lem:exp}
Assume the first condition of Proposition~\ref{prop:sparse}. There are complex
coefficients $b_{j,\sigma}(w)$ and an even continuous function $H_w$ vanishing at
infinity, independent of $\sigma$, such that
\begin{equation}\label{eq:spinexp}
 A_{\sigma,n}(F;w)=\sum_j b_{j,\sigma}(w)\lambda_j(n)
                 +\sum_{d\mid n} H_w\big(\log(n/d^2)\big).
\end{equation}
For every $B\ge0$ we have $\sum_j |b_{j,\sigma}(w)|(1+|t_j|)^B<\infty$. With $*$
denoting ordinary convolution on $\mathbb R$,
\begin{align}
 H_w*k_v &= H_v*k_w
        \quad\text{for any two such tests},\label{eq:commcon}\\
 \lim_{T\to\infty}\int_{\mathbb R}e^{-u^2/(2T^2)}
         \big(H_w(u)-M k_w(u)\big)\,du&=0 .\label{eq:massH}
\end{align}
These assertions also hold for a continuous $F\in L^2(X)$ without a cusp hypothesis, taking $M=0$.
\end{lemma}

\begin{proof}
Put $U=F-M\Theta_1$. Modularity of $\Theta_1$ follows from Poisson summation, given
explicitly in \eqref{eq:poisson} below. In the standard fundamental domain define
\[
 U^{(0)}(x+iy)=\mathbf1_{\{y\ge2\}}U_0(y),\qquad
 U^{(1)}=U-U^{(0)}
\]
and extend the two terms by invariance. For the separate $L^2$ assertion take
$U^{(1)}=F$ and $U^{(0)}=0$. The next two truncation estimates are then unnecessary.

\head{Nonconstant modes in the cusp.}
Under the cusp hypothesis the compact part of $U^{(1)}$ lies in $L^2$. Above height
$Y\ge2$ this function has horizontal mean zero and magnitude $O(\sqrt y)$. For a
smooth compactly supported test $\psi$ the periodic Poincar\'e inequality gives
\begin{align*}
 \left|\int_{y>Y}U^{(1)}\overline\psi\,d\omega\right|
 &\le\left(\int_{y>Y}|U^{(1)}/y|^2\,d\omega\right)^{1/2}
       \left(\int_{y>Y}|\psi-\psi_0|^2\,dx\,dy\right)^{1/2}\\
 &\le C Y^{-1}\|\partial_x\psi\|_{L^2(\{y>Y\},dx\,dy)}
 \le C Y^{-1}\|(1+\Delta)^{1/2}\psi\|_2 .
\end{align*}
The first squared integral is $O(\int_Y^\infty y^{-3}\,dy)$. The flat derivative
norm occurs because the hyperbolic Dirichlet integral in dimension two has flat
density. It follows that ordinary truncations of $U^{(1)}$ converge in $H^{-1}(X)$,
the dual of the form domain of $1+\Delta$.

For these truncations apply the $L^2$ resolution to \eqref{eq:unfold}. By the
spectral theorem the dual norm gives squared spectral weights $(1+\lambda)^{-1}$ at
Laplace eigenvalue $\lambda$. Denote the limiting cuspidal and continuous
coefficients by $a_j$ and $a(t)$. The test $\Psi_{\sigma,w}$ has squared spectral
weights of every positive polynomial order, by applying powers of $\Delta$.
Cauchy--Schwarz therefore gives the asserted summability for
\[
 b_{j,\sigma}(w)=a_j(\phi_j,\Psi_{\sigma,w}),
\]
as well as integrability of $a(t)B_w(t)$ with every polynomial weight. For fixed
$n$, $T_n$ is bounded on $L^2$ and its spectral multipliers thus remain bounded for
this passage to the limit. The constant projection vanishes against the test. This
proves the required expansion for $U^{(1)}$, with continuous contribution
$\int_{\mathbb R} \lambda_t^{\rm Eis}(n)a(t)B_w(t)\,dt/(4\pi)$.

\head{The scalar truncation.}
Set $s_0=\log 2$ and $L(s)=e^{-s/2}U_0(e^s)$ for $s\ge s_0$. This is of bounded
variation and tends to zero, since the corresponding scalar function for $\Theta_1$
decreases to one. Truncate $U^{(0)}$ at height $e^B$. Its cuspidal projections
vanish, and its continuous coefficient equals
\[
 a_B^{(0)}(t)=\int_{s_0}^B L(s)
       \left(e^{-its}+\overline{\varphi(t)}e^{its}\right)\,ds .
\]
For $S\ge s_0$ define $V_S=2\sup_{s\ge S}|L(s)|+
\operatorname{Var}_{[S,\infty)}L$. Integration by parts on the tail gives, uniformly in $B$ for $t\ne0$,
\begin{equation}\label{eq:bv}
 |a_B^{(0)}(t)|\le 2\int_{s_0}^S|L(s)|\,ds+\frac{2V_S}{|t|}.
\end{equation}
In particular the coefficients are $O(1/|t|)$ on taking $S=s_0$. Since $V_S\to0$,
the tail estimate proves convergence at each $t\ne0$ to a limit $a^{(0)}(t)$ with
$|t|\,|a^{(0)}(t)|\to0$ as $t\to0$.

The product with $B_w$ is uniformly bounded near zero by \eqref{eq:eis}. On
$|t|\ge1$ a common integrable bound follows from $B_w\in L^2$ and $|t|^{-1}\in L^2$
there. Since $|\lambda_t^{\rm Eis}(n)|\le d(n)$, dominated convergence is valid for
every fixed $n$. The tested pairing has already stabilized by the compactness
observation after \eqref{eq:unfold}. This procedure defines only the product needed
by the probe. It assigns no $L^2$ spectral transform to the untruncated scalar tail.

\head{The even kernel and its mass.}
Let $\operatorname{ev}f(u)=(f(u)+f(-u))/2$. Combining \eqref{eq:circleprobe} at
$R=1$ with \eqref{eq:eismult}, set
\begin{equation}\label{eq:hexpl}
 H_w(u)=M k_w(u)+\operatorname{ev}
     \int_{\mathbb R} e^{itu}\big(a(t)+a^{(0)}(t)\big)B_w(t)\,
                          \frac{dt}{4\pi}.
\end{equation}
Evenization leaves the divisor sum unchanged. The integrability just established and
the Riemann--Lebesgue lemma give continuity and decay. Equation \eqref{eq:commcon}
follows from $B_w(t)\widehat k_v(t)=B_v(t)\widehat k_w(t)$, the evenness of the
kernels and Fubini's theorem.

Testing the integral in \eqref{eq:hexpl} against $e^{-u^2/(2T^2)}$ inserts the
multiplier $\sqrt{2\pi}\,T e^{-T^2t^2/2}$. Outside $[-1,1]$ the integral tends to
zero by the $L^1$ bounds. Inside this interval the $a(t)$ term costs $O_w(T^{-1/2})$
by local $L^2$ and the norm of $Tt e^{-T^2t^2/2}$ in $L^2$. For the scalar term,
\eqref{eq:bv} and the zero of $B_w$ give an upper bound
\[
 C_w\left(T^{-1}\int_{s_0}^S|L(s)|\,ds+V_S\right)
\]
even before the upper cutoff is removed. First let $T\to\infty$ at fixed $S$, then
$S\to\infty$. This proves \eqref{eq:massH} without assuming integrability of $H_w$.
\end{proof}

\Needspace{7\baselineskip}\section{Prime averages}\label{sec:arith}

For a fixed interval $I=[a,b]\subset(0,\infty)$ with $a<b$, let
\[
 \mathbb E_{I,P} f(p)=
 \frac{\displaystyle\sum_{aP\le p\le bP} f(p)\log p}
      {\displaystyle\sum_{aP\le p\le bP}\log p},
\]
where both sums run over primes. The denominator is asymptotic to $(b-a)P$. Write
$\|f\|_{r,I,P}$ for the corresponding probability $L^r$ norm. We distinguish
estimates for fixed forms from the bound that permits summation over the full spectrum.

\Needspace{5\baselineskip}
\begin{lemma}[Prime moments]\label{lem:prime}
For fixed $j,k$, as $P\to\infty$,
\begin{align}
 \mathbb E_{I,P}\lambda_j(p)&\longrightarrow0,\qquad
 \mathbb E_{I,P}\lambda_j(p)\lambda_k(p)\longrightarrow\delta_{jk},
      \label{eq:primeavg}\\
 \mathbb E_{I,P}|\lambda_j(p)|^4&=O_{j,I}(1).\label{eq:fourth}
\end{align}
There is an absolute exponent $B_0$ such that for every $j$ and all sufficiently
large $P$ depending only on $I$,
\begin{equation}\label{eq:uniform}
 \|\lambda_j\|_{2,I,P}\le C_I(1+|t_j|)^{B_0}.
\end{equation}
\end{lemma}

\begin{proof}
We spell out the reduction to the prime number theorems of Kaneko and Thorner
\cite[arXiv v2, Thms.~2.4--2.6]{KT}, whose logarithmic derivative sums include prime
powers. Use the level-one unitary cuspidal $\mathrm{GL}_2$ representations $\pi_j$
attached to the chosen weight-zero forms. Their central characters are trivial, so
the representations are self-dual. The unramified parameters satisfy
$\alpha_p\beta_p=1$ and $\lambda_j(p)=\alpha_p+\beta_p$ (suppressing $j$ on the
parameters). A single logarithmic derivative has coefficient
$\alpha_p^\ell+\beta_p^\ell$ at $p^\ell$ after removal of $\log p$. A pair has the
product of the two power sums.

For the self-pair the prime powers are nonnegative since these coefficients are
absolute squares. Theorem 2.5 of \cite{KT} bounds the sum through $x$ by $O(x)$
beyond a fixed power of the analytic conductor product, uniformly at fixed degrees.
A possible exceptional zero term is subtracted and does not spoil this upper bound.
The conductor at level one is bounded by a fixed polynomial in $1+|t_j|$. To control
smaller $x$ and to remove prime powers, we record the needed local and fourth-moment bounds.

No $\pi_j$ admits a nontrivial character self-twist. Comparing central characters
would force the twist to be quadratic. A character ramified at a finite place
destroys sphericity there, and there is no nontrivial quadratic character of
$\mathbb Q$ unramified at all finite places. Theorem 9.3 of Gelbart and Jacquet
\cite{GJ} therefore gives the cuspidal adjoint lift and the bound
$|\alpha_p|,|\beta_p|\le p^{1/4}$. Below the conductor threshold, the elementary
estimate $|\lambda_j(p)|^2\le4p^{1/2}$ costs at most a fixed power of the conductor.
Above it, drop the nonnegative higher powers in the self-pair sum. Taking $x=bP$ and
dividing by the interval weight proves \eqref{eq:uniform}.

The lift is self-dual with first prime coefficient $\lambda_j(p)^2-1$. Apply the
same self-pair theorem to the lift at fixed $j$ and drop prime powers to get
\[
 \sum_{p\le x}|\lambda_j(p)^2-1|^2\log p\ll_j x.
\]
This proves \eqref{eq:fourth}. The coefficient of the original logarithmic
derivative at $p^2$ is $\lambda_j(p)^2-2$. The fourth moment and Cauchy--Schwarz
bound the mixed-pair square contribution through $x$ by $O_{j,k}(\sqrt x)$. For
$\ell\ge3$ the local pair coefficient is at most $4(p^\ell)^{1/2}$ in modulus. There
are $O(x^{1/3}\log x)$ candidate powers, giving $O(x^{5/6}(\log x)^2)$ after
weighting. The single-form higher powers satisfy the same required $o(x)$ bound.

For the first moment use Theorem 2.4 of \cite{KT}, for the diagonal pair Theorem
2.5, and for distinct fixed pairs Theorem 2.6. The pole occurs precisely for $j=k$
by multiplicity one and the one-dimensional spherical line at level one with fixed
archimedean parity. In particular the mixed-pair theorem is used only for fixed
$j,k$. Its conductor range need not be polynomial. No simplicity assumption on
Laplace eigenvalues enters. For each fixed representation an exceptional real zero
below one contributes $o(x)$. After the preceding removal of prime powers,
differencing at fixed interval endpoints proves \eqref{eq:primeavg}.
\end{proof}

\Needspace{7\baselineskip}\section{Eliminating the cuspidal spectrum}\label{sec:elim}

Fix $w\ge0$ as above and assume the sparse sign condition. We combine
Lemma~\ref{lem:prime} with Lemma~\ref{lem:exp}, either under the first cusp
hypothesis of Proposition~\ref{prop:sparse} or in its $L^2$ version with $M=0$.
Write $b_j=b_{j,+}(w)$ and $D_{j,I}=C_I(1+|t_j|)^{B_0}$ as in \eqref{eq:uniform}.

\subsection{Products of two distinct primes}

Fix $u>0$ and $0<\epsilon<e^u-1$. Take independent weighted prime averages over
\[
 p\in [e^uP,(1+\epsilon)e^uP],\qquad
 q\in [P,(1+\epsilon)P].
\]
Call the two fixed relative intervals $I$ and $I'$. They are disjoint, so
$\lambda_j(pq)=\lambda_j(p)\lambda_j(q)$. For each fixed $j$ the average tends to
zero by \eqref{eq:primeavg}. The mean absolute contribution from a tail of the
cuspidal sum is bounded by
\[
 \sum_{j\notin J}|b_j|D_{j,I}D_{j,I'}
\]
for any finite set $J$. This tends to zero as $J$ exhausts the basis by
Lemma~\ref{lem:exp}, uniformly for large $P$ at the chosen $\epsilon$.

At $n=pq$ the divisor sum in \eqref{eq:spinexp} equals
\[
 2H_w(\log(pq))+2H_w(\log(p/q)).
\]
The first term tends uniformly to zero by Lemma~\ref{lem:exp}. The second differs
from $2H_w(u)$ by at most twice the oscillation about $u$ on a neighborhood of
radius $\log(1+\epsilon)$. Every average of $A_{+,pq}(F;w)$ for sufficiently large
$P$ is real and nonnegative. Thus the distance from $2H_w(u)$ to $[0,\infty)$ is
bounded by twice that oscillation after taking $P\to\infty$. Now let
$\epsilon\downarrow0$. Continuity and evenness give $H_w(u)\ge0$ on all of $\mathbb
R$. In particular no uniform prime estimate for shrinking relative widths is required.

Positivity now allows us to pass from Gaussian averages to the integral over the
whole line. Monotone convergence gives
\begin{equation}\label{eq:mass}
 H_w\in L^1(\mathbb R),\qquad
 \int_{\mathbb R}H_w(u)\,du=M\int_{\mathbb R}k_w(u)\,du .
\end{equation}
If $M=0$ this already forces $H_w=0$.

\subsection{Single primes}

On $I=[1,2]$ let $\mathbb E$ and $\|\cdot\|_r$ denote the preceding prime average
and norm at scale $P$. By \eqref{eq:spinexp},
\[
 s_p:=\sum_j b_j\lambda_j(p)
      =A_{+,p}(F;w)-2H_w(\log p).
\]
For large $P$ this is real and bounded below by $-o(1)$ uniformly on the interval.
Its mean tends to zero by \eqref{eq:primeavg}, and its second moment is bounded.
Indeed the tail in the $L^2$ norm is at most $\sum_{j\notin J}|b_j|D_{j,I}$. The
same bound times $D_{k,I}$ controls the mean pairing of the tail with any fixed
$\lambda_k$. Thus
\[
 \mathbb E|s_p|\longrightarrow0,\qquad
 \mathbb E\big[s_p\lambda_k(p)\big]\longrightarrow b_k .
\]
For the first limit, use $|s_p|=s_p+2\max(0,-s_p)$. For the second, use
\eqref{eq:primeavg} on each finite sum before removing the tail.

A vanishing first absolute moment alone does not control the pairing with an
unbounded sequence. For $L_0>0$ split according to whether $|\lambda_k(p)|\le L_0$.
Cauchy--Schwarz gives
\[
 |\mathbb E[s_p\lambda_k(p)]|
 \le L_0\,\mathbb E|s_p|+
       \frac{\|s\|_2\|\lambda_k\|_4^2}{L_0}.
\]
By \eqref{eq:fourth}, sending $P\to\infty$ and then $L_0\to\infty$ gives $b_k=0$.
Only the fixed partner needs a fourth moment.

This holds for every nonnegative test $w$. Since $b_k=a_k(\phi_k,\Psi_{+,w})$, it
follows that $a_k=0$. Otherwise the first positive Fourier coefficient of $\phi_k$
would vanish identically by unfolding. Applying \eqref{eq:unfold} to
$T_n\phi_k=\lambda_k(n)\phi_k$ would then kill every positive coefficient.
Reflection parity would kill the negative ones and cuspidality the constant
coefficient, contrary to normalization. This removes the cuspidal part for both
signs using only positive-index tests.

\begin{proof}[Proof of Corollary~\ref{cor:sign}]
In the $L^2$ case \eqref{eq:mass} gives zero for every $H_w$. The last argument and
\eqref{eq:spinexp} give zero for every test of every nonzero mode. Continuity
implies that $F$ depends only on $y$. Under inversion the image height at fixed $y$
spans $(0,1/y]$ as $x$ varies. This forces constancy.
\end{proof}

\Needspace{7\baselineskip}\section{Reconstructing the measure}\label{sec:reconstruct}

\begin{proof}[Proof of Proposition~\ref{prop:sparse}]
Choose smooth nonnegative tests $w_\ell$ supported on $(\ell,\ell+1)$, normalized by
$\int_{\mathbb R}k_{w_\ell}=1$. These kernels form an approximate identity. Indeed
\[
 e^{-2\pi(\ell+1)(\cosh u-1)}
 \le\frac{k_{w_\ell}(u)}{k_{w_\ell}(0)}
 \le e^{-2\pi\ell(\cosh u-1)} .
\]
Integration over $|u|\le \ell^{-1/2}$ bounds $k_{w_\ell}(0)$ by $O(\sqrt\ell)$, and
the upper bound makes the mass outside any fixed neighborhood of zero tend to zero.

By \eqref{eq:mass}, $H_{w_\ell}(u)\,du$ are positive even measures of mass $M$.
Extract a subsequence converging weakly against $C_0(\mathbb R)$ to an even positive
measure $\rho$ of mass at most $M$. This follows from weak-star compactness and
separability of $C_0(\mathbb R)$. For each fixed $w$ and $u$ pass to the limit in
\[
 (H_w*k_{w_\ell})(u)=(k_w*H_{w_\ell})(u).
\]
The left side tends to $H_w(u)$ by approximation. The right side tests the measures
against $k_w(u-\cdot)\in C_0(\mathbb R)$. Hence
\begin{equation}\label{eq:rho}
 H_w=k_w*\rho,\qquad \rho(\mathbb R)=M .
\end{equation}
The mass equality follows on integrating the convolution for any nonzero nonnegative
$w$ and using \eqref{eq:mass}. In particular no mass is lost at infinity.

Push $\rho$ forward under $u\mapsto e^{|u|/2}$ to obtain $\nu$ on $[1,\infty)$.
Reversal of the divisor list in \eqref{eq:circleprobe} and \eqref{eq:rho} now give
\[
 A_{\sigma,n}(F;w)=
 \int_{[1,\infty)} A_{\sigma,n}(\Theta_R;w)\,d\nu(R),\qquad n\ge1 .
\]
Each divisor sum is finite and uniformly bounded in $R$ for fixed $n,w$. At this
stage we know the total mass of $\nu$, but we have no first-moment estimate. The
integral of the full circle sums could therefore still diverge.

\head{Subtracting before integrating.}
Poisson summation in $a$ gives
\begin{equation}\label{eq:poisson}
 \Theta_R(\tau)-R=R\sum_{(k,b)\ne(0,0)}
       \exp\!\left(-\pi R^2\frac{|k-b\tau|^2}{y}\right).
\end{equation}
The right side is modular invariant by relabeling. On compact sets the quadratic
form in the exponent is bounded below by a fixed positive multiple of $k^2+b^2$.
Thus the sum including the prefactor is locally $O(Re^{-c_*R^2})$ for $R\ge1$. We
can form the continuous invariant
\[
 F(\tau)-\int_{[1,\infty)}(\Theta_R(\tau)-R)\,d\nu(R).
\]
Its tests at all nonzero frequencies vanish. The compact height support at fixed $n$
justifies the interchange with the radius integral by \eqref{eq:poisson}. As in
Corollary~\ref{cor:sign}, the difference is constant, say $C_*$. Taking the scalar
coefficient at a large height shows that $C_*$ is real.

\head{Restoring the subtracted term.}
Use the two axes $ab=0$ in \eqref{eq:circle}, counting the origin once. Put
\[
 D_R(y)=R-2\sqrt y\sum_{a\ge1}e^{-\pi y a^2/R^2}.
\]
The decreasing Gaussian gives $0\le D_R(y)\le 2\sqrt y$ by comparison with its
integral on $[0,\infty)$. Grouping the terms before integration therefore yields the
finite identity
\[
 F_0(y)-M\sqrt y=C_*-\int D_R(y)\,d\nu(R)
     +2\sqrt y\int\sum_{b\ge1}e^{-\pi y b^2R^2}\,d\nu(R).
\]
For sufficiently large $y$ the second condition of the proposition gives
\[
 \int D_R(y)\,d\nu(R)\le C_*+2M\sqrt y\sum_{b\ge1}e^{-\pi y b^2}.
\]
At every fixed radius $D_R(y)\to R$ as $y\to\infty$. Fatou's lemma yields $\int
R\,d\nu(R)\le C_*$. Undoing the subtraction gives \eqref{eq:mixture} with
$C=C_*-\int R\,d\nu(R)\ge0$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:classification}]
The proposition gives existence and \eqref{eq:atom}. Conversely, any pair $C,\nu$ in
\eqref{eq:mixture} gives a finite value at $iy$ by \eqref{eq:poisson} and the first
moment. Each circle is modular invariant, and its energies satisfy
\[
 \frac12(a^2/R^2+b^2R^2)\ge |ab|.
\]
The two spins $\pm n$ have equal measures by reflection of one lattice coordinate.
The constant contributes the scalar measure given by \eqref{eq:diagonal}, with
$E=2r^2$. Tonelli's theorem at $x=0$ and absolute convergence on the horizontal line
justify adding all these measures.

Equality of functions determines the Fourier coefficients at each height. For each
spin this gives equality of the Laplace transforms for all positive arguments.
Multiplication by $e^{-2\pi y_0 E}$ at any fixed $y_0>0$ gives finite measures to
which uniqueness of the Laplace transform applies. Removing the tilt recovers the
original measures, proving support and parity. The two spin-one lattice points on
each circle recover $\nu$ by the inverse map in Corollary~\ref{cor:rows}, after
which the constant is fixed by subtraction.
\end{proof}

\Needspace{7\baselineskip}\section{Sharpness and scope}

At the self-dual radius $R=1$ with unit weight, the two roots of the spin-one
inversion coincide but the two sign choices remain distinct. Spin $49$ has mass six,
with energy $49$ of multiplicity two from $d=7$ and energy $1201$ of multiplicity
four from $d=1,49$. These multiplicities illustrate why the divisor sum in
\eqref{eq:rows} uses the spin-one measure without an additional factor of two.

For $R\ne S$ in $[1,\infty)$, $\Theta_R-\Theta_S$ is invariant and has vanishing
threshold atom. Its spin-one measure is the difference of two distinct atoms of
equal weight. Hence the absence of a threshold atom permits spin in a signed change
of spectrum. In another direction, $\Theta_1-1$ retains every nonzero Fourier
coefficient of $\Theta_1$ and has the same normalized scalar limit, yet its scalar
coefficient is less than $\sqrt y$ at large $y$. This is why the second condition of
Proposition~\ref{prop:sparse} is needed even after the spinning sector has been determined.

\Needspace{11\baselineskip}\phantomsection
\end{document}